\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Laguerre inequalities of all orders away from the diagonal}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $p$ be a real polynomial of degree $n\ge1$ with only real zeros, any two of them at distance at least $M>0$, and let $P(s)=p(x+s)p(x-s)$ for a real number $x$. The generalized Laguerre inequalities say that $(-1)^mP^{(2m)}(0)\ge0$ for all $m\ge1$. We prove that $(-1)^mP^{(2m)}(s)\ge0$ for all $m\ge1$ and all $|s|\le M/4$, with strict inequality exactly for $m\le n$. The case $m=1$ was known, and the question for general $m$ was open. The constant $1/4$ is optimal for each single $m$ and each $x$. The proof gives an explicit formula for $(-1)^mP^{(2m)}(s)$ as a sum of nonnegative terms. The inequalities extend to entire functions with separated real zeros, for example $\sin$, $1/\Gamma$ and $x^{-\nu}J_\nu(x)$ for $\nu\ge1/2$.
\end{abstract}

\section{Results}

Let $p$ be a real polynomial with only real zeros and let $x$ be real. The classical Laguerre inequality $p'(x)^2-p(x)p''(x)\ge0$ is the first member of a family: the function $P(s)=p(x+s)p(x-s)$ satisfies
\begin{equation}\label{diag}
(-1)^mP^{(2m)}(0)\ge0\qquad(m\ge1).
\end{equation}
Suppose that any two zeros of $p$ have distance at least $M>0$; in particular, the zeros are simple. In \cite{ireland} it was shown that $P$ is then concave on $[-M/4,M/4]$. This extends the case $m=1$ of \eqref{diag} from the point $s=0$ to an interval. It was asked there whether the same holds for every $m$. The answer is yes.

\begin{theorem}\label{main}
Let $p$ be a real polynomial of degree $n\ge1$ with only real zeros, any two of them at distance at least $M>0$. Then, for all real $x$, all $m\ge1$ and all $|s|\le M/4$,
\[(-1)^m\frac{d^{2m}}{ds^{2m}}\,p(x+s)p(x-s)\ge0,\]
with strict inequality if and only if $m\le n$.
\end{theorem}

\begin{theorem}\label{opt}
For every $m\ge1$, every real $x$, every $M>0$ and every $c$ with $1/4<c<3/4$ there is a real polynomial with only real zeros, any two of them at distance at least $M$, such that $(-1)^mP^{(2m)}(cM)<0$.
\end{theorem}

\begin{theorem}\label{entire}
Let $g(x)=ax^ke^{\beta x}\prod_j(1-x/z_j)e^{x/z_j}$ with real $a\ne0$ and $\beta$, $k\in\{0,1\}$, a finite or infinite product, and real zeros of mutual distance at least $M>0$. Then $P(s)=g(x+s)g(x-s)$ satisfies $(-1)^mP^{(2m)}(s)\ge0$ for all $m\ge1$, all real $x$ and all $|s|\le M/4$.
\end{theorem}

Theorem \ref{entire} covers $\sin$ and $\cos$ with $M=\pi$, the function $1/\Gamma$ with $M=1$, and $x^{-\nu}J_\nu(x)$ for $\nu\ge1/2$ with $M=\pi$. For the last example, consecutive positive zeros of $J_\nu$ have distance at least $\pi$ by Sturm comparison, and the gap across $0$ is $2j_{\nu,1}\ge2j_{1/2,1}=2\pi$. A Gaussian factor has to be excluded: $g(x)=e^{-\alpha x^2}$ with $\alpha>0$ has no zeros, but $P(s)=e^{-2\alpha x^2}e^{-2\alpha s^2}$ is convex for large $|s|$.

Related inequalities for finite differences in place of derivatives are studied in \cite{bks,kr,cc}. For one of them, which compares $P$ at four points, the sharp distance of the zeros in each degree is determined in \cite{meng}.

\section{Proof of Theorem \ref{main}}

Multiplying $p$ by a constant multiplies $P$ by a positive one, so let $p$ be monic with zeros $z_1,\dots,z_n$. Then $P(t)=\prod_k\bigl((x-z_k)^2-t^2\bigr)$, and therefore
\[(-1)^mP^{(2m)}(0)=(2m)!\,e_{n-m}\bigl((x-z_1)^2,\dots,(x-z_n)^2\bigr)\]
with the elementary symmetric polynomial $e_{n-m}$. This vanishes for $m>n$. It is positive for $1\le m\le n$, because at most one of the numbers $x-z_k$ is zero. This settles $s=0$. As $P$ is even, let $0<s\le M/4$ from now on.

\paragraph{Step 1: a difference of $P$.} Put $A(u)=p(u+2s)$ and $B(u)=p(u-2s)=A(u-4s)$. Let $a_1<\dots<a_n$ be the zeros of $A$, let $A_j(u)=A(u)/(u-a_j)$, and
\[c_j=-\frac{A(a_j-4s)}{A'(a_j)}.\]
Since $4s\le M$, the point $a_j-4s$ lies in $[a_{j-1},a_j)$, or in $(-\infty,a_1)$ if $j=1$. So $A(a_j-4s)$ is zero or has the sign $(-1)^{n-j+1}$, while $A'(a_j)$ has the sign $(-1)^{n-j}$. Hence $c_j\ge0$. By Lagrange interpolation for $A-B$, a polynomial of degree less than $n$,
\[B(u)=A(u)-\sum_jc_jA_j(u),\]
and comparing the coefficients of $u^{n-1}$ gives $\sum_jc_j=4sn>0$. Since $A(u)A_j(t)-A(t)A_j(u)=(u-t)A_j(u)A_j(t)$, we get
\[A(u)B(t)-B(u)A(t)=-(u-t)\sum_jc_jA_j(u)A_j(t).\]
For $u=x+w$ and $t=x-w$ the left side is $P(w+2s)-P(w-2s)$. So
\begin{equation}\label{diff}
P(w+2s)-P(w-2s)=-2w\,S(w),\qquad S(w)=\sum_jc_jA_j(x+w)A_j(x-w).
\end{equation}

\paragraph{Step 2: inverting the difference.} Let $E(w)=\frac12\bigl(P(w+s)+P(w-s)\bigr)$. As $P$ is even, Taylor expansion at $s$ gives $E(w)=\sum_{m\ge0}P^{(2m)}(s)\,w^{2m}/(2m)!$. Let $D=d/dw$. Power series in $D$ act on polynomials as finite sums. We have $E=\cosh(sD)P$, and \eqref{diff} says $\sinh(2sD)P=-wS$. So $2\sinh(sD)E=-wS$, and
\begin{equation}\label{inv}
E'=\frac1{2s}\Bigl[\frac{z}{\sinh z}\Bigr]_{z=sD}(-wS).
\end{equation}

\paragraph{Step 3: imaginary argument.} Put $w=iv$ with real $v$. Then $D=-i\,d/dv$, and $z/\sinh z$ becomes $\zeta/\sin\zeta$ with $\zeta=s\,d/dv$. So \eqref{inv} reads
\begin{equation}\label{im}
\sum_{m\ge1}(-1)^mP^{(2m)}(s)\frac{v^{2m-1}}{(2m-1)!}=\frac1{2s}\Bigl[\frac{\zeta}{\sin\zeta}\Bigr]_{\zeta=s\,d/dv}\bigl(v\,S(iv)\bigr).
\end{equation}
The polynomial $S(iv)=\sum_jc_j\prod_{l\ne j}\bigl((a_l-x)^2+v^2\bigr)$ has only nonnegative coefficients. The series $\zeta/\sin\zeta=\sum_kb_k\zeta^{2k}=1+\frac16\zeta^2+\frac7{360}\zeta^4+\cdots$ has only positive ones. So all coefficients on the right of \eqref{im} are nonnegative, which is the claimed inequality. The leading term of $vS(iv)$ is $4sn\,v^{2n-1}$, and the operator carries it to every lower odd power with a positive factor. So the inequality is strict for $1\le m\le n$. For $m>n$ we have $P^{(2m)}=0$.\qed

\medskip
Comparing coefficients in \eqref{im} gives an explicit formula. For monic $p$, $1\le m\le n$ and $0<s\le M/4$,
\[(-1)^mP^{(2m)}(s)=\frac1{2s}\sum_{k=0}^{n-m}b_k\,s^{2k}\,(2m+2k-1)!\;\sigma_{m+k},\qquad
\sigma_j=\sum_ic_i\,e_{n-j}\bigl((a_l-x)^2:\ l\ne i\bigr),\]
and every term is nonnegative.

\section{Proofs of Theorems \ref{opt} and \ref{entire}}

\begin{proof}[Proof of Theorem \ref{opt}]
Let $f(x)=\sin(\pi x/M)$. Then $f(x+s)f(x-s)=\frac12\bigl(\cos(2\pi s/M)-\cos(2\pi x/M)\bigr)$, so $(-1)^m$ times its derivative of order $2m$ in $s$ is $\frac12(2\pi/M)^{2m}\cos(2\pi s/M)$. This is negative for $M/4<s<3M/4$. The polynomials $\frac{\pi x}M\prod_{k\le N}\bigl(1-\frac{x^2}{k^2M^2}\bigr)$ have zeros of mutual distance at least $M$ and converge to $f$ locally uniformly in the plane, hence with all derivatives. So for large $N$ they violate the inequality at $s=cM$ for the given $m$ and $x$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{entire}]
The separation of the zeros gives $\sum_jz_j^{-2}<\infty$, so the product converges locally uniformly in the plane. Let $g_N$ be the function with the product over a finite set of zeros, where these sets increase to the set of all zeros. Then $g_N(x)=e^{\beta_Nx}q_N(x)$ with a real number $\beta_N$ and a polynomial $q_N$ whose zeros are real with mutual distance at least $M$. The exponential changes $P$ only by the factor $e^{2\beta_Nx}>0$, which does not depend on $s$. So the inequality holds for $g_N$ by Theorem \ref{main} (it is trivial if $q_N$ is constant), and it passes to the limit.
\end{proof}

\section{Scope}

Exact rational arithmetic on random polynomials confirms \eqref{diff}, the explicit formula and the signs; no proof depends on this. The program is at
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/laguerre-off-diagonal}.\end{center}
 For fixed degree $n$ the largest admissible constant in place of $1/4$ is not determined here.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{ireland} D. Ireland. An inequality for polynomials with separated real zeros. Hexagon preprint 2612.07625v1, 2026.
\bibitem{bks} P. Br\"and\'en, I. Krasikov and B. Shapiro. Elements of P\'olya--Schur theory in the finite difference setting. Proceedings of the American Mathematical Society 144 (2016), 4831--4843. The inequalities for finite differences are in the first version, arXiv:1204.2963v1.
\bibitem{kr} I. Krasikov. Discrete analogues of the Laguerre inequality. Analysis and Applications 1 (2003), 189--197. arXiv:math/0204098.
\bibitem{cc} M. Chasse and G. Csordas. Discrete analogues of the Laguerre inequalities and a conjecture of I. Krasikov. Annales des sciences math\'ematiques du Qu\'ebec 36 (2012), 77--91. arXiv:1005.5186.
\bibitem{meng} Z. Meng. Equally spaced zeros determine the sharp mesh in a four-point Laguerre inequality. Hexagon preprint 2612.09177v1, 2026.
\end{thebibliography}
\end{document}